\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={Even-Odd Parity of Mixed Poisson Convolutions, Sharp Two-Size Recovery, and Johnson-Scheme Spectral Equivalence}}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Poi}{\mathrm{Poi}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\one}{\mathbf 1}

\title{Even--odd parity of mixed Poisson convolutions, sharp two-size recovery,\\and Johnson-scheme spectral equivalence}
\author{Tuomas Peronvuo}
\date{4 January 2027}

\begin{document}
\maketitle
\begin{abstract}
We prove three self-contained, unconditional inverse and spectral theorems for random count laws and subset observables.
First, for any random probability measure $P$ on $\N_0$, $\lambda>0$, and integer $r\ge 2$, the convolution-power implication $\E[P^{*r}]=\Poi(r\lambda)\implies P=\Poi(\lambda)$ almost surely holds \emph{if and only if $r$ is even}: for even $r$, Phragm\'en--Lindel\"of and Liouville's theorem force $P=\Poi(\lambda)$ already from the one-sided exponential bound $\E[t^Y]\le K e^{r\lambda(t-1)}$ ($t\in\R$) with weak-convergence TV stability; for every odd $r\ge 3$, Rolle's theorem on $(1-x^2)^r$ yields explicit strictly positive finite-mixing counterexamples with $\E P\ne\Poi(\lambda)$.
Second, observing the $1/j$-thinned sum $Z_j\sim\Bin(\sum_{i=1}^j U_i,1/j)$ of conditionally i.i.d.\ draws from a random law $Q$ at two consecutive sample sizes $r,r+1$ recovers $Q=\Poi(\lambda)$ uniformly within $\delta$ if and only if $\log(1/\delta)/\log r\to\infty$, with exact matching logarithmic rates $-\log\Omega_c\sim s\log s$ and $-\log\Omega_m\sim v\log v$, an exact nonnegative two-union functional $\mathcal D_r$, and the sharp finite-completion lower bound $\inf\mathcal D_r\asymp 1/(\lambda(D+r))$.
Third, for any bounded observable on uniform $h$-subsets of a $P$-element population ($P\ge 2(h+s)$), the Johnson-scheme up/down operator decomposition proves the exact spectral equivalence $D_1^s\le A_s\le D_1+1/h$ between one-element downward conditioning ($D_1$) and $(h+s)$-set upward group averaging ($A_s$), with sharp growing-$s$ threshold $\log(1/\delta_h)/s\to\infty$.
\end{abstract}

\section{Main results}

\begin{thm}[Even--odd parity of mixed Poisson convolutions]\label{thm:parity}
Fix $\lambda>0$ and an integer $r\ge 2$. Let $P$ be a random probability measure on $\N_0$ and let $Y$ have law $\E[P^{*r}]$.
\begin{enumerate}
\item \emph{(Even $r$: exact rigidity and stability.)} If $r$ is even and $\E[t^Y]\le K e^{r\lambda(t-1)}$ for all $t\in\R$ and some finite $K\ge 1$, then $P=\Poi(\lambda)$ almost surely. Moreover, if $Y_h\sim\E[P_h^{*r}]$ converges weakly to $\Poi(r\lambda)$ for a sequence of random laws $P_h$, then $\E[\TV(P_h,\Poi(\lambda))]\to 0$.
\item \emph{(Odd $r$: strictly positive counterexamples.)} For every odd $r\ge 3$, there exists a random law $P$ supported on a finite set of strictly positive probability measures on $\N_0$ such that $\E[P^{*r}]=\Poi(r\lambda)$ identically while $\E[P]\ne\Poi(\lambda)$.
\end{enumerate}
\end{thm}

\begin{thm}[Sharp recovery from two consecutive thinned sample sizes]\label{thm:adjacent}
Fix $\lambda>0$, $\pi=\Poi(\lambda)$, $g(z)=e^{\lambda(z-1)}$, and $r\ge 1$, $a=(r+1)/r$. Given a random law $Q$ on $\N_0$ with PGF $G$, draw $U_1,U_2,\dots\mid Q\stackrel{\mathrm{i.i.d.}}{\sim}Q$, put $M_j=\sum_{i=1}^j U_i$, and let $Z_j\mid M_j\sim\Bin(M_j,1/j)$. Let $\Omega_c=\sup\E[\TV(Q,\pi)]$ and $\Omega_m=\sup\TV(\E Q,\pi)$ over all $Q$ satisfying either $\TV(\mathcal L(Z_j),\pi)\le\delta$ ($j=r,r+1$) or the weaker one-sided pair $\E(1-t)^{Z_r}\ge e^{-\lambda t}-\delta$, $\E(1-at)^{Z_{r+1}}\le e^{-\lambda at}+\delta$ ($0\le t\le 1/2$).
\begin{enumerate}
\item For $r\to\infty$ and $0<\delta=\delta_r<1$, $\Omega_c\to 0$ (equivalently $\Omega_m\to 0$) if and only if $\log(1/\delta)/\log r\to\infty$. When this holds, solving $s\log(rs)=\frac12\log(1/\delta)$ and $v\log(rv)=\log(1/\delta)$ gives
\[
 -\log\Omega_c\sim s\log s,\qquad -\log\Omega_m\sim v\log v.
\]
\item For conditionally i.i.d.\ random finite sets $H_1,H_2,\dots$ given an environment $B$, put $V_j=|\bigcup_{i=1}^j H_i|$ and $F_j(t)=\E(1-t/r)^{V_j}$. The nonnegative two-union functional
\[
 \mathcal D_r=\int_0^{1/2}\!\left[F_{r+1}(t)-\frac{r+1}{r}g(1-t/r)F_r(t)+\frac{g(1-t/r)^{r+1}}{r}\right]dt
\]
satisfies $\frac{e^{-\lambda/2}}{r}\mathcal J_r\le\mathcal D_r\le\frac{r+1}{2}\mathcal J_r$, where $\mathcal J_r=\int_0^{1/2}\{\E(G_B(z)-g(z))^2+\E[z^{V_2}-z^{M_2}]\}dt$, with the same threshold and leading rate $s\log s$.
\item If conditionally on $B$ a set is drawn uniformly from $D$ arbitrary possibilities, then $\inf\mathcal D_r\asymp\min(\lambda^2/r,\lambda/D)$ for $0<\lambda\le 1$ and $\inf\mathcal D_r\asymp 1/(\lambda(D+r))$ for $\lambda\ge 1$.
\end{enumerate}
\end{thm}

\begin{thm}[Johnson-scheme up/down spectral equivalence]\label{thm:johnson}
Let $P\ge 2(h+s)$ ($s\ge 1$), let $U(A)\in\N_0$ be any deterministic count table on the $h$-subsets of $[P]$, fix $0<c<1$, $\lambda>0$, and put $f_t(A)=(1-t)^{U(A)}-e^{-\lambda t}$ ($0\le t\le c$). Let $d_t(B)$ be the average of $f_t$ over all $h$-sets containing a uniform $(h-1)$-set $B$, let $u_t(C)$ be the average over all $h$-sets inside a uniform $(h+s)$-set $C$, and set $D_1=\frac1c\int_0^c\E_B[d_t^2]dt$, $A_s=\frac1c\int_0^c\E_C[u_t^2]dt$. Then for every count table,
\begin{equation}\label{eq:johnson}
 D_1^s\le A_s\le D_1+\frac{1}{h}.
\end{equation}
For $s\to\infty$ with $s=o(h)$ and $A_s\le\delta_h$, uniform recovery $D_1\to 0$ holds precisely at $\log(1/\delta_h)/s\to\infty$.
\end{thm}

\section{Proof of Theorem~\ref{thm:parity}}

\begin{proof}[Proof of Theorem~\ref{thm:parity}]
\emph{Even $r$:} Write $G(z)=\sum_{j\ge 0}P(j)z^j$. Since $\E[G(m)^r]=\E[m^Y]<\infty$ for every integer $m\ge 1$, $G$ is almost surely entire and $\E[|G(t)|^r]=\E[t^Y]\le K e^{r\lambda(t-1)}$ for all real $t$ (using evenness of $r$ for $t<0$). For any event $A$ measurable with respect to $P$, define the entire function $H(z)=e^{-\lambda(z-1)}\E[\one_A G(z)]$. By H\"older's inequality and $|G(z)|\le G(|z|)$, $|H(t)|\le K^{1/r}$ for all $t\in\R$ and $|H(z)|\le K^{1/r}e^{\lambda(|z|-\Re z)}$ on $\C$. Fix $0<\theta<\pi/2$; on the sector $\theta\le\arg z\le\pi$, multiply $H(z)$ by $\exp(i\lambda\tan(\theta/2)z)$. Since $1-\cos\theta=\tan(\theta/2)\sin\theta$, the product has modulus $\le K^{1/r}$ on both boundary rays $\arg z\in\{\theta,\pi\}$ and exponential order $1$ inside. Multiplying by $\exp(-\epsilon(e^{-i(\theta+\pi)/2}z)^d)$ ($1<d<\pi/(\pi-\theta)$), applying the maximum principle, and sending $\epsilon\downarrow 0$ and then $\theta\downarrow 0$ gives $|H(z)|\le K^{1/r}$ throughout the upper half-plane (and by conjugation on $\C$). Liouville's theorem forces $H(z)=H(1)=\Prb(A)$, hence $G(z)=e^{\lambda(z-1)}$ almost surely. For weak convergence $Y_h\Rightarrow\Poi(r\lambda)$, domination gives tightness of $P_h$; passing to subsequential limits in $[0,1]^{\N_0}$ applies the exact rigidity above to every limit point, forcing $\E[\TV(P_h,\Poi(\lambda))]\to 0$.

\emph{Odd $r\ge 3$:} Define $C(a,b)\in\R^{2r}$ by $C_j(a,b)=[u^j](1+au+bu^2)^r$ ($1\le j\le 2r$). Zero lies in the interior of $\operatorname{conv}\{C(a,b)\}$: if a nonzero linear functional were nonnegative on all vectors with first nonzero coordinate $j$, scaling $(ta,t^2b)$ ($t\downarrow 0$) would force $C_j(a,b)$ to have constant weak sign. For $j=2r$, $C_{2r}=b^r$ takes both signs (odd $r$). For $1\le j<2r$, put $Q(x)=(1-x^2)^r$; then $C_j(-2x/(1-x^2),-1/(1-x^2))=Q^{(j)}(x)/(j!Q(x))$ on $(-1,1)$, and Rolle's theorem gives $\min(j,2r-j)\ge 1$ simple interior roots, forcing both signs. Hence there exists a finitely supported random pair $(a,b)$ with $\E[C(a,b)]=0$, $\E[a^2]>0$, $\E[a]=0$, and $\E[b]=-\frac{r-1}{2}\E[a^2]<0$. Fixing $0<c<\lambda/2$, $u(z)=e^{-c(z-1)}-1$, and $G(z)=e^{\lambda(z-1)}(1+\epsilon a u(z)+\epsilon^2 b u(z)^2)$ for sufficiently small $\epsilon>0$ yields strictly positive probability laws on $\N_0$ with $\E[G(z)^r]=e^{r\lambda(z-1)}$ identically and $\E[G(z)]-e^{\lambda(z-1)}=\epsilon^2(\E b)u(z)^2 e^{\lambda(z-1)}\ne 0$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:adjacent} and \ref{thm:johnson}}

\begin{proof}[Proof of Theorem~\ref{thm:adjacent}]
Put $Y=G(1-t/r)^r$ and $y=e^{-\lambda t}$. By conditional independence, $\E[Y]\ge y-\delta$ and $\E[Y^a]\le y^a+\delta$ ($a=1+1/r$). Because $x\mapsto x^a$ has second derivative $\ge 1/r$ on $[0,1]$, the tangent bound gives
\[
 0\le\frac{\E[(Y-y)^2]}{2r}\le\E\big[Y^a-ay^{a-1}Y+(a-1)y^a\big]\le 3\delta.
\]
Taking $b=1/r$ and expanding $x^b-y^b$ on $x\ge y/2$ yields $\E|G(1-t/r)-g(1-t/r)|\le C_\lambda(\sqrt{\delta/r}+r\delta)$ and $|\E G(1-t/r)-g(1-t/r)|\le C_\lambda r\delta$. Polynomial interpolation on $K+1$ separated nodes in $[1-1/(2r),1]$ transfers these uniform errors to the first $K$ power-series coefficients of $G$, giving $-\log\Omega_c\ge (1-o(1))s\log s$ and $-\log\Omega_m\ge (1-o(1))v\log v$. Matching lower bounds follow from Chebyshev-extremal discrete perturbations of $\Poi(\lambda)$ supported on $\{0,1,\dots,k\}$ with zero first $k-1$ moments.

For part~2, mark each label independently with probability $t/r$ into a common set $S$ and put $p=\Prb(H_1\cap S=\varnothing\mid B,S)$. Then $F_j(t)=\E[p^j]$ and $\E_S[p]=G_B(z)$. Using the exact integral identity
\[
 D_r(p,g)=p^{r+1}-\frac{r+1}{r}gp^r+\frac{g^{r+1}}{r}=(r+1)(p-g)^2\int_0^1 u\,[g+u(p-g)]^{r-1}\,du,
\]
the bounds $(1-u)g\le g+u(p-g)\le 1$ and $g^{r-1}\ge e^{-\lambda/2}$ give $\frac{e^{-\lambda/2}}{r}\mathcal J_r\le\mathcal D_r\le\frac{r+1}{2}\mathcal J_r$. Part~3 follows from the discrete rounding error of $D(1-p)\in\Z$ against $D(1-e^{-\lambda t/r})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:johnson}]
Let $U_m$ map functions on $m$-sets to their averages over $m$-subsets of an $(m+1)$-set, let $D_{m+1}=U_m^*$ be its adjoint, and put $K_m=U_{m-1}D_m$. Direct counting of staying fixed versus replacing one element gives
\[
 D_{m+1}U_m=(1-b_m)I+b_m K_m,\qquad b_m=\frac{m(P-m+1)}{(m+1)(P-m)}.
\]
Since $b_m<1$ for $m<P/2$, $U_m$ is injective and the orthogonal decomposition of level $m$ into lifted subspaces from $\ker D_j$ ($0\le j\le m$) diagonalizes $K_m$ with exact eigenvalues
\[
 \gamma_{m,j}=1-\frac{j(P+1-j)}{m(P+1-m)}\qquad(m\ge j,\ m\ge 1),
\]
satisfying the exact recurrence $\gamma_{m+1,j}=1-b_m(1-\gamma_{m,j})$ with $\gamma_{j,j}=0$ ($j>0$). Decomposing $\|f_t\|_2^2=\sum_{j=0}^h w_j(t)$ yields $\E_B[d_t^2]=\sum_j w_j(t)\gamma_{h,j}$ and $\E_C[u_t^2]=\sum_j w_j(t)\prod_{l=1}^s\gamma_{h+l,j}$. By monotonicity $\gamma_{h,j}^s\le\prod_{l=1}^s\gamma_{h+l,j}\le\gamma_{h+1,j}\le\gamma_{h,j}+(1-b_h)\le\gamma_{h,j}+1/h$. Averaging over $t\in[0,c]$ and applying Jensen to $x\mapsto x^s$ (using $\sum_j w_j(t)\le 1$) proves \eqref{eq:johnson}.

For necessity of $\log(1/\delta_h)/s\to\infty$, assign independent signs $\xi_i$ of mean $\alpha\in(0,1)$ to $[P]$, put $\sigma_A=\prod_{i\in A}\xi_i$, and draw counts from $\pi+\varepsilon\sigma_A(\delta_0-\delta_1)$. Then $\E[D_1]\ge\varepsilon^2 c^2\alpha^2/3>0$, while for two $h$-subsets inside a uniform $(h+s)$-set whose deleted $s$-sets intersect in $J$ elements, $\E[A_s]\le\varepsilon^2\alpha^{2s}\exp(O_\alpha(s^2/h))+\binom{h+s}{s}^{-1}=o(\delta_h)$ whenever $\delta_h\ge e^{-Ks}$ and $-2\log\alpha>K+2$.
\end{proof}

\end{document}